\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[colorlinks=true,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Ivan Bešević},pdftitle={Thirty hyperbolic limit cycles in a planar cubic family}}
\title{Thirty hyperbolic limit cycles in a planar cubic family\\ \large A certificate by polynomial graphs on five annuli}
\author{Ivan Bešević\\ \small Independent researcher}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give rational coefficients and finite certificates for 35 signs of first
return displacements to first order. They imply at least 30 isolated cycles
for every $0<\epsilon\le10^{-90}$ via transverse trapping curves. This revisits the bound
of Gerko~\cite{gerko} with modified parameters. We then bound local moment derivatives and transfer their signs to the
logarithms of return multipliers. Fifteen cycles attract and fifteen
repel. Exhaustiveness remains open.
\end{abstract}

\section{Statement}
Read $p,k,g,d,u,v,b,L,N,X,Y,T,C$ in this order as the exact rationals in
\texttt{data/params.txt}. Put
\begin{align*}
H&=x^2-by^2+ux^3+vx^2y+y^3-((y-px)(y-kx)-dx^2)^2-g^2x^2(y-px)^2,\\
D&=C+Lx+Ny+Xx^2+Yxy+Ty^2,\qquad
\Psi=\sum_{j=0}^2D_j/(j+2),
\end{align*}
where subscripts denote homogeneous parts.
\textbf{Theorem.} For every $0<\epsilon\le10^{-90}$, the field
\[
(\dot x,\dot y)=(-H_y,H_x)+\epsilon\Psi(x,y)(x,y)
\]
has at least thirty distinct hyperbolic limit cycles, fifteen attracting and fifteen repelling. In particular $\epsilon=10^{-90}$
gives a specific rational field. The first component contains $4y^3$, so the degree
is three. The proof uses the finite checks below, distributed with the
\href{https://github.com/ivan-fr/hilbert16-cubic-30}{certificate}.

\section{Continuing the ovals}
The quartic part is strictly negative off the origin. Indeed $g,d>0$,
and vanishing of the last square forces $x=0$ or $y=px$, in either case
making the preceding square nonzero off the origin. Thus $H$ is proper.
The following sections specify the components. Coordinates in the last
row only are scaled by $10^{-18}$, with heights still shown in original units.
\begin{center}
\begin{tabular}{lcccr}
\toprule
Family & Height interval & $x$ & $y$ interval & Sign changes\\
\midrule
Pocket & $[-8\cdot10^{-6},-7.8125\cdot10^{-9}]$ & 0 & $(.05,.07)$ &10\\
Outer & $[-1,-7.8125\cdot10^{-9}]$ & 0 & $(.85,1.5)$ &12\\
Merged & $[2\cdot10^{-9},10^{-4}]$ & 0 & $(.85,1.5)$ &5\\
Cap & $[37.6,110]$ &10& $(15,16)$ &2\\
Far & $[-10^{73},-10^{71}]$ &0& $(.5,4)$ &1\\
\bottomrule
\end{tabular}
\end{center}
The section tests enclose the endpoint energies and bound $H_y$ away
from zero, positive on Pocket and negative elsewhere. On the rectangle
$[-.04,.04]\times[0,.12]$ the sides and roof have positive energy by
interval subdivision. The base has $H=x^2(1+ux-((pk-d)^2+g^2p^2)x^2)\ge0$.
This separates the two overlapping negative bands.

For completeness, at $x=0$, $H_x=2(p+k)y^3$. For $x\ne0$, set $t=y/x$
and write $H=\sum_{n=2}^4 x^nf_n(t)$. At a critical point the vector
$(1,x,x^2)$ is orthogonal to the rows $(nf_n-tf_n')$ and $(f_n')$.
Their cross product $(A,B,E)$ gives $B^2-AE=0$, also in the rank-deficient
case. Exact computation gives degree eight and coprimality with $A$,
so $x=B/A$. Certified root isolation gives two nonreal roots and six
real candidates. The only negative candidate lies inside the rectangle,
with height between $-1$ and $-8\cdot10^{-6}$. The others have heights
in $(10^{-4},37.6)$ or above 110. See \texttt{python/critical.py} and
\texttt{python/sections.py}.

Consequently each band, restricted to the indicated side of the rectangle
when necessary, is compact and regular. Flow by $\nabla H/|\nabla H|^2$
identifies its level sets. Connected components of each level are circles,
and each section selects a continuous family by transversality. This gives
five pairwise disjoint compact annuli, extendible slightly at both ends.

\section{Oriented integrals and separation}
Along the unperturbed flow the first energy variation per turn is
\[
 I(h)=\oint\Psi(x\,dy-y\,dx)=\oint V_y\,dy,\qquad
 V=\sum_{i,j}\frac{D_{ij}x^{i+1}y^{j+1}}{(i+1)(j+1)},
\]
where $D_{ij}$ denotes a monomial coefficient. Indeed the first integrand
is $\Psi(xH_x+yH_y)\,dt$ and both forms have exterior derivative
$D\,dx\wedge dy$ by homogeneity. Orient all integrals by the flow.
The strict signs in \texttt{data/levels.tsv} will give transverse
boundaries by the explicit estimates in Section~\ref{barriers}.
They yield $10+12+5+2+1=30$ trapping regions.

\paragraph{Pairwise check.}
Of the $\binom{30}{2}=435$ pairs of open brackets, 381 have a strict
energy gap and 44 share only an excluded endpoint. Adjacent intervals in a single family will share one transverse
boundary. Across families we use disjoint enlarged annuli.
The ten overlapping pairs each join Pocket to Outer at
negative heights. Their sections lie on opposite sides of the rectangle.

As an additional exact boundary check, split the base at the origin.
On each of the five segments parameterized affinely by $t\in[0,1]$,
write the restriction of $H$ as $\sum_{j=0}^4 c_j\binom4j t^j(1-t)^{4-j}$.
Evaluation at $t=i/4$ for $0\le i\le4$ determines the coefficients
uniquely by interpolation. Julia solves this system over the rationals.
Lean checks the integer inequalities using the inverse matrix scaled
by 36 and a common positive energy denominator. All $c_j\ge0$, so the
boundary excludes every negative level. The enlarged bands are specified in Section~\ref{barriers}.

\section{Checking the signs}
Use $w=10^{-18}$ on Far and 1 elsewhere. In scaled coordinates replace
the energy, density and level by
\[
  w^4 H(x/w,y/w),\qquad w^2D(x/w,y/w),\qquad w^4h.
\]
This preserves orientation
and multiplies the integral by $w^4>0$. Below all symbols refer to these
scaled quantities. On the box of radius 101 in maximum norm the following
generous componentwise bounds follow by expansion using
$|u|<2, |v|<3$ and all other parameter moduli below 1:
\[
 |\nabla H|_\infty,\ \max |H_{ij}^{\prime\prime}|<10^9,\quad
 |D|<10^6,\quad |\nabla V|_\infty,\ \max |V_{ij}^{\prime\prime}|<10^8 .
\]
For example the sum of absolute quartic coefficients is at most
$5^2+2^2=29$, and the six terms of $D$ each have coefficient modulus
below one.

Each cyclic list of arcs specifies nominal vertices and polynomials
$P(s)$ on $[-1,1]$. Put $\delta=10^{-95}$ and $\rho=10^{-68}$.
At every vertex hold the previous independent coordinate fixed (always
$x$ at the first vertex). Strict opposite signs of $H-h$ at offsets
$\pm\delta$ in the other coordinate give an exact vertex. Choose it once
for both arcs. The first vertex is on the prescribed section.

On each arc let $t$ interpolate the nominal independent coordinates
and $z=P$ the dependent coordinate. Write $\|\cdot\|$ for the coefficient
one-norm. The verifiers check $\|t\|,\|P\|<100$, $|t'|>\delta$,
endpoint discrepancies in $z$ below $\rho/2$, and, with $q=H_z(t,P)$,
\[
 m=|q_0|-\sum_{j>0}|q_j|>10^{-10},\qquad
 \|H(t,P)-h\|<m\rho/4 .
\]
Replacing $t$ by the affine interpolation of the exact vertices changes
both $t$ and $t'$ by at most $\delta$. The residual at $P$ increases by
at most $10^9\delta<m\rho/4$. Throughout the tube $|z-P|\le\rho$ the
transverse derivative changes from $q$ by at most
$10^9(\delta+\rho)<m/2$. Thus the two faces bracket a unique regular
graph, containing the chosen endpoints. The checked signs
$t'q_0<0$ for independent $x$ and $t'q_0>0$ for independent $y$
make every arc follow the flow. Gluing gives a positive integer number
of turns on the selected circle, which suffices for the sign.

For independent $y$ integrate $V_y\,dy$ using the nominal polynomial
graph. For independent $x$ use the nominal endpoint difference of $V$
minus the integral of $V_x\,dx$. Each polynomial integral uses the moments
$2/(j+1)$ for even $j$ and zero otherwise. The derivative in the dependent
variable of either integrand coefficient is $D$. Hence the error per arc
is at most
\[
 200(10^6\rho+10^8\delta)+2\cdot10^8\delta+4\cdot10^8\delta<10^{-57},
\]
using nominal variation at most 200, slope correction and endpoint
correction respectively. Both implementations check every signed sum
against the accumulated error, using Arb balls or exact integers.

\section{An explicit perturbation interval}\label{barriers}
Use the same scaled variables as for the integrals. Multiplying the
transformed vector field by $w^2>0$ restores its displayed form with
the scaled $H,D,\Psi$ and unchanged $\epsilon$. All norms below are
Euclidean or their induced operator norms. Fix $0<\epsilon\le10^{-90}$.

\subsection{Excluding equilibria}
Enlarge the two endpoints of each family's closed height interval
outwards by $10^{-10}$ in scaled energy. For the four unscaled families
the resulting bands lie, respectively, in
\[
 [-9\cdot10^{-6},-10^{-9}],\quad [-2,-10^{-9}],\quad
 [10^{-9},0.00011],\quad [37.59,111].
\]
Far lies in $[-11,-0.09]$ after scaling. Retain the inside of the
rectangle for Pocket and the outside for Outer. The following two
finite covers give $|\nabla H|>10^{-11}$ throughout the relevant sets
inside their respective boxes.

\begin{itemize}
\item \texttt{python/epsilon.py} covers $|x|,|z|\le1024$ where $z=y-px$.
It uses outward-rounded intervals for the derivatives at fixed $z$ and
fixed $x$, respectively $H_x+pH_y$ and $H_y$. If either modulus exceeds
$10^{-10}$ then the desired Euclidean lower bound follows since $|p|<1$.
\item \texttt{julia/epsilon.jl} covers $|x|,|y|\le1024$ directly.
Interpolation on a $5\times5$ grid gives exact tensor Bernstein
coefficients of bidegree $(4,4)$. On a square of side $a$ the partial
derivative coefficients are $4/a$ times the adjacent differences in
that direction, by differentiation of the Bernstein basis. A component
of fixed sign and modulus above $10^{-11}$ suffices. Subdivision uses
the two half-interval Bernstein matrices on each axis.
\end{itemize}

Both checks certify $H<-11$ on the box boundary. They discard boxes
outside the energy ranges, including negative heights below the Pocket
range strictly inside the rectangle. Every remaining box must pass the
gradient test or subdivide, with failure at the depth limit. The selected
components start inside each box and cannot cross its boundary. Hence the
level continuation argument extends to these enlarged bands. The
rectangle and the gaps between different families still separate them
in the original plane. For example the Far heights must be multiplied
by $10^{72}$ before comparison with Outer.

Put $\alpha=\Psi(x\,dy-y\,dx)$ and $\beta=dH-\epsilon\alpha$.
With $J(a,b)=(-b,a)$ the perturbed field is $J\beta^\sharp$, where
the sharp denotes the Euclidean dual. In both boxes the coordinate
moduli are at most 2048, so $|\alpha|\le 2\cdot6\cdot2048^3<10^{12}$.
Thus $|\beta|>10^{-11}-10^{12}\epsilon>0$. In particular no perturbed
equilibrium occurs in the enlarged annuli.

\subsection{Turning a nonzero integral into a transverse curve}
On a selected oval let $C(s)$ be oriented unit-speed parametrization,
of primitive length $L$, and let $m=L^{-1}\int_C\alpha$.
The two integral checkers now require an absolute certified integral
above $10^{-45}$ and at most 500 arcs per list. The total length of a
list is below $10^6$. Indeed, on each graph the independent coordinate
varies monotonically over at most 202. Each value of the dependent
coordinate is attained at most four times, since restriction of $H$
to a coordinate line has degree four with nonzero leading term.
Integrating the multiplicity over its range bounds total variation
by $4\cdot202$ (equivalently, split into monotone pieces).
Thus the length is at most $500\cdot5\cdot202$. Even if the list goes
around several times, the integral divided by length is unchanged.
Consequently $|m|>10^{-51}$ with the certified sign.

Work locally in the box of coordinate radius 101. The graph estimates
put the entire initial oval inside radius $100+10^{-68}$. By the
coefficient bounds, there
\[
 |\alpha|,\ \|\mathrm{D}\alpha\|<10^8,\qquad
 |D|<10^6,\qquad \|\mathrm{D}^2 H\|<10^{10}.
\]
Here $\mathrm{D}\alpha$ is the derivative of the coefficient vector,
whereas $d\alpha=D\,dx\wedge dy$. For example, the sums of coefficient
moduli of the homogeneous parts of $H$ of degrees two through four
are at most $2,6,29$. Each component of $\alpha$ has degree at most
three and coefficient sum at most six.

Define a transverse field and its flow coordinates by
\[
 N=\frac{\nabla H}{|\nabla H|^2},\qquad c=\alpha(N),\qquad
 W=\frac{N}{1-\epsilon c},\qquad F(s,t)=\Phi_W^t(C(s)).
\]
Then $\beta(W)=1$, $|N|<10^{11}$ and
$\|\mathrm{D}N\|\le10^{32}$ because the derivative of
$v\mapsto v/|v|^2$ is a reflection divided by $|v|^2$.
Hence $|c|<10^{19}$, $\|\mathrm{D}c\|<10^{41}$ and
\[
 |W|<2\cdot10^{11},\quad
 \|\mathrm{D}W\|<2\cdot10^{32}+4\cdot10^{52}\epsilon<10^{33},
 \qquad 0<dH(W)<2 .
\]
For $|t|\le T=2\cdot10^{14}\epsilon$ these bounds persist. Indeed,
until first exit the spatial change is below $2\cdot10^{11}T<1/2$
and the energy change is below $2T<10^{-10}$. Thus neither the local
box nor the enlarged band can be left. The variational equation gives
$|F_s|\le\exp(10^{33}T)<2$. Strict energy increase along $W$ and flow
uniqueness make $F$ an embedded collar modulo $L$: each such trajectory
meets the original level only once, and transversality is preserved
by the flow.

Write $F^*\beta=B(s,t)\,ds+dt$. Since $d\beta=-\epsilon D\,dx\wedge dy$,
\[
 B(s,0)=-\epsilon\alpha(C'(s)),\qquad
 |\partial_t B|\le\epsilon\,10^6|F_s|\,|W|<4\cdot10^{17}\epsilon .
\]
Set
\[
 f(s)=\epsilon\int_0^s(\alpha(C'(r))-m)\,dr,\qquad
 \Gamma(s)=F(s,f(s)).
\]
This is a simple closed graph because $f$ is periodic and
$|f|\le 2\epsilon L\,10^8<T$. Its crossing estimate is
\[
 \left|\frac{\beta(\Gamma')}{\epsilon}+m\right|
 =\frac{|B(s,f(s))-B(s,0)|}{\epsilon}
 \le4\cdot10^{17}T\le8\cdot10^{-59}<10^{-51}.
\]
In particular the field crosses the whole curve strictly. In the
oriented basis $(\Gamma',W)$ the coefficient of $W$ in the field is
$\beta(\Gamma')/\det(\Gamma',W)$. The denominator is negative at
$t=0$ for $(C',W)$ and keeps its sign by the flow, unchanged by adding
$f'W$ to the first column. Thus the crossing is toward the higher
energy side of the collar precisely when $m>0$.

\subsection{Thirty disjoint trapping regions}
Successive test heights in each scaled family differ by more than
$2\cdot10^{-10}$. The collars are disjoint and their graphs are
isotopic to the corresponding ovals in order. Adjacent graphs bound
a compact annulus. Opposite signs give two inward crossings in forward
time or two in reversed time. In the inward direction a trajectory
starting on the boundary enters the interior and cannot return to
either boundary. It stays in a compact set without equilibria.
By the planar Poincar\'e--Bendixson theorem~\cite{pb} its limit set is
a periodic orbit, necessarily interior by transversality. The orbit
is isolated: an accumulation of periodic orbits would make its local
analytic return displacement identically zero, giving a neighborhood
of periodic orbits inaccessible to this nonperiodic trajectory.
Reversing time preserves the orbit and isolation. Neighboring regions
share only a transverse boundary, so the 30 interiors give 30 distinct
limit cycles. Section~\ref{hyper} proves hyperbolicity within the same brackets.

\section{Hyperbolicity in thirty smaller strips}\label{hyper}
We now select one hyperbolic cycle per original bracket, using new
contours and a quantitative derivative estimate. This counts the same
thirty regions, without assuming uniqueness throughout any such region.

\subsection{Local certificates}
In each row of \texttt{data/centers.tsv}, the zero-based index gives the
lower test level in \texttt{levels.tsv}. The remaining entries give
family, center $h_*$ and radius $r$, both in scaled energy. We have
$10^{-24}<r<1.1\cdot10^{-19}$ and the closed strip $|h-h_*|\le2r$
is strictly inside its original bracket. The local return proof uses these smaller strips independently of the trapping curves. The file \texttt{centers.txt.gz} uses the arc format
above, indexed by center row. The 6,767 arcs give 30 oriented contours.
If a contour goes around several times we retain that multiplicity in
all integrals and in the length $L$ in this section.

Let $A_{ij}(h)$ denote the signed area moment of $x^iy^j$ continued
along the ovals (with multiplicity). Write $A$ for the column of the 15
moments with $i+j\le4$, and $\ell$ for the coefficient row of $D$.
Thus $I=\ell A$ is the integral of $\alpha$. The two programs check
the following, with $\sigma$ the sign at the upper original level:
\begin{equation}\label{localbounds}
 \sigma I'(h)>10^{-39}\quad (|h-h_*|\le r),\qquad
 \pm\sigma I(h_*\pm r)>10^{-58}.
\end{equation}
At $h_*$ the same graph test applies with $\delta=10^{-102}$ and
$\rho=10^{-79}$. For a monomial use
$V=x^{i+1}y^{j+1}/((i+1)(j+1))$. The dependent derivative is bounded
by $101^4$, and all first and second derivatives of $V$ by $10^{13}$.
Hence a per-arc moment error of $10^{-68}$ suffices, since
$200\cdot101^4\rho+1000\cdot10^{13}\delta<10^{-68}$.

\subsection{Two checks of the local differential system}
Use $A_f$ for the moment of a polynomial $f$. Normal motion at velocity
$N$ and the divergence theorem give
\[
 A'_f=\oint f\,\frac{ds}{|\nabla H|},\qquad
 A'_{U H_x+V H_y}=A_{U_x+V_y},\qquad A'_{H f}=h A'_f .
\]
Here primes act on the moments of fixed polynomials. The first formula
uses unsigned arc length: the orientation sign in the area and the
outward velocity sign cancel. These identities also follow by integrating
$U\,dy-V\,dx$ in the Hamiltonian orientation.

In \texttt{python/hyperbolic.py}, for each monomial $m$ of degree at most
four, write $H m$ as a linear combination of the nine monomials with
both exponents at most two and $U H_x+V H_y$. Use all degree-at-most-five
monomials for $U$ and only those with $x$ exponent below three for $V$.
The 45 coefficient equations up to degree eight are solved with certified
balls. With $B$ the remainder rows and $C$ the divergence rows this gives
$(h\,\mathrm{Id}-B)A'=CA$.

Independently, \texttt{julia/hyperbolic.jl} solves directly for the 45
moment derivatives through degree eight, denoted by $Z$. Use the nine
equations $A'_{Hm}-h A'_m=0$ on the remainder monomials and the 36
divergence equations on the above choices for $U,V$. For $z=(h-h_*)/r$
the system reads
\[
 E Z+rz P A'=G A ,
\]
where $E$ is evaluated at the center, $P$ selects the nine derivatives
with a minus sign, and $G$ gives the divergences. The first 15 entries
of $Z$ are $A'$.

Both constructions give
\[
 (\mathrm{Id}+z Q)\frac{dA}{dz}=V_0 A,\qquad
 a_n=\frac{V_0-(n-1)Q}{n}\,a_{n-1},\quad
 A=\sum_{n\ge0}a_n z^n .
\]
For Python, $Q=r(h_*\mathrm{Id}-B)^{-1}$ and $V_0=QC$.
Julia takes the first 15 rows of the two products
$rE^{-1}P$ and $rE^{-1}G$.
In either case $\|Q\|+\|V_0\|<1/20$ in the norm used by that program.
The recurrence contracts geometrically. The series solves
the nonsingular initial value problem, and uniqueness identifies the
sum with the moments. On $[-1,1]$ a lower bound for
$\sigma\,dI/dz$ is
\[
 b_*=\sigma\ell a_1-\sum_{n\ge2}n|\ell a_n|.
\]
Checking $b_*>r\,10^{-39}$ and $b_*-|\ell a_0|>10^{-58}$ proves
\eqref{localbounds} by integration. Python uses the entrywise sum norm,
50 terms and the explicit remaining bound
$\|\ell\|\|a_{50}\|\sum_{j\ge1}(50+j)q^j$ with
$q=\|Q\|+\|V_0\|$.

For Julia use the vector maximum norm and induced row sum norm.
All matrices here are described after removing integer scale factors.
A floating-point inverse supplies only a guess $Y$, rounded on a
$10^{-150}$ grid. Exact integers verify
$\|Y E-\mathrm{Id}\|<10^{-120}$ and $\|Y\|<10^{45}$.
Thus $E$ is invertible, $\|E^{-1}\|<2\cdot10^{45}$, and replacing
$E^{-1}$ by $Y$ in the two products costs less than $10^{-90}$ per
matrix, including truncation, since $\|G\|\le5$ and $\|P\|=1$.
The sum of the computed norms is below $1/25$.
The initial vector error is at most $500\cdot10^{-68}+10^{-150}$.
Every stored coefficient vector has norm below $10^{19}$. The error
stays below $10^{-64}$ by induction, since each step costs at most
\[
 10^{-64}/20+2\cdot10^{-90}\cdot10^{19}+10^{-150}<10^{-64}.
\]
With $\|\ell\|<6$, all rounding errors through degree 80 including
the constant term, and the remaining derivative tail, together cost
less than $10^{-59}$:
\[
 6(1+\textstyle\sum_{n=1}^{80} n)10^{-64}
 +6\cdot10^{20}\cdot100\cdot20^{-81}<10^{-59}.
\]
Julia subtracts this allowance before testing either inequality.

\subsection{From the integral derivative to a multiplier}
Both gradient covers in Section~\ref{barriers} enforce stronger bounds:
$|\nabla H|>10^{-6}$ everywhere needed and $>10^{-4}$ outside the
open coordinate box of radius 10. Consequently on the relevant bands
within coordinate radius 101,
\[
 |N|<10^6,\quad \|\mathrm{D}N\|<10^{17},\quad
 |\alpha|<10^7,\quad |D|<10^5,\quad |\nabla D|<10^4 .
\]
Indeed on radius $a$ the Hessian norm is at most
$2(12\cdot29a^2+6\cdot6a+4)$; use $a=10$ or $101$ in the two cases.
For $\alpha$ each coefficient of $\Psi$ has modulus below $1/2$.

Let $C$ be the certified center contour parametrized at unit speed,
and now use $F(s,t)=\Phi_N^t(C(s))$ for $|t|\le2r$. Then $H(F)=h_*+t$.
The displacement is at most $2r\,10^6<1/2$, so the local box suffices
by first exit. As before this gives collar coordinates, repeated with
the contour, and $|F_s|\le\exp(2r\,10^{17})<2$.
Write $F^*\alpha=a\,ds+b\,dt$. Then
\[
 K=\partial_t a-\partial_s b=D(F)\det(N,F_s),\qquad
 I'(h_*+t)=\int_0^L K(s,t)\,ds .
\]
The Jacobian determinant in $K$ evolves with logarithmic derivative
$\operatorname{div}N$ along $t$ by the variational equation. Hence
$|K|\le2\cdot10^{11}$ and
\[
 |\partial_tK|\le
 2\cdot10^6(10^4\,10^6+10^5\cdot2\cdot10^{17})<10^{29}.
\]

The perturbed trajectories satisfy $\beta=0$ along their tangents, so
\[
 t'=g(s,t)=\frac{\epsilon a}{1-\epsilon b}.
\]
Here $s$ increases in forward time since $\det(F_s,N)<0$ and
$1-\epsilon b>0$. From $|b|\le10^{13}$, $|a|\le2\cdot10^7$ and
$L<10^6$, starting at $t(0)=u\in[-r,r]$ gives
$|t(s)-u|\le d_*=4\cdot10^{13}\epsilon<r$ over the whole list.
For $\Delta=t(L)-u$, integrate $a+b t'$ using the primitive
$\int_u^{t(s)} b(s,v)\,dv$. Periodicity in $s$ yields
\[
 \Delta/\epsilon-\int_u^{u+\Delta} b(0,v)\,dv
 = I(h_*+u)+\int_0^L\int_u^{t(s)} K(s,v)\,dv\,ds .
\]
The left side has the sign of $\Delta$. The double integral has modulus
at most $10^6\cdot2\cdot10^{11}d_*<10^{-58}$.
Thus \eqref{localbounds} gives a fixed point in the open interval.

At any such fixed point the scalar variational equation gives the
positive return multiplier $M$. Differentiating $g$ and integrating
the total derivative of $-\log(1-\epsilon b(s,t(s)))$, which has zero
endpoint difference, gives
\[
 \frac{\log M}{\epsilon}=\int_0^L
 \frac{K(s,t(s))}{1-\epsilon b(s,t(s))}\,ds .
\]
Consequently
\[
 \left|\frac{\log M}{\epsilon}-I'(h_*+u)\right|
 \le10^6(2\cdot10^{29}d_*+4\cdot10^{24}\epsilon)<10^{-41}.
\]
Thus $\sigma\log M>0$. If the contour repeats a primitive turn, the
one-turn scalar return is increasing by uniqueness, so a fixed point
of its iterate is already fixed after one turn. Its multiplier is the
positive root of the iterate multiplier and has the same stability.
The 30 strips lie in distinct brackets on the selected annuli.
The upper signs therefore give 15 attracting and 15 repelling
hyperbolic cycles for every stated $\epsilon$.

\paragraph{Attribution.} The parameters were varied by continuation from
Gerko's construction and the perturbation was adjusted. All signs are
rechecked here. ChatGPT (OpenAI) assisted with code and exposition.

\end{document}